\documentclass[11pt,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,txfonts,indentfirst}
\usepackage[a4paper,textwidth=15cm,textheight=24.129cm,headheight=14pt,headsep=18pt]{geometry}
\usepackage{xcolor}
\definecolor{navy}{RGB}{15,57,152}
\usepackage[hyperfootnotes=false]{hyperref}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=navy,urlcolor=navy,linktoc=all,
pdftitle={Linear modulation of polynomial ergodic averages and bilinear convergence at equal degrees},
pdfauthor={Ziming Wang},
pdfsubject={Pointwise convergence, Wiener-Wintner averages and variation estimates}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}

\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\Q}{\mathbb Q}
\newcommand{\HH}{\mathcal H}
\newcommand{\KK}{\mathcal K_{\mathrm{rat}}}

\newcommand{\PP}{\mathcal P}
\newcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\abs}[1]{\left|#1\right|}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\allowdisplaybreaks[1]
\title{\bfseries Linear modulation of polynomial ergodic averages and bilinear convergence at equal degrees}
\author{Ziming Wang\thanks{E-mail: \texttt{Zimingwang@bupt.edu.cn}.}}
\date{}
\begin{document}
\maketitle
\vspace{-1.15em}
\begingroup
\renewcommand{\thefootnote}{}
\endgroup

\begin{abstract}
Let $T$ preserve a probability measure and be invertible. For each
$f\in L^p$, $p>1$, the averages of $e^{2\pi i n\theta}f(T^{P(n)}x)$
converge on a common set of full measure for all real $\theta$ and all
integer-valued polynomials $P$ of degree at least two. This treats the
index modulation in a question of Bourgain and Weiss
\cite[Final remarks, (3)]{Bo}. We also prove pointwise convergence for
bounded bilinear averages along two polynomials with the same leading
term and nonconstant difference. A change of variables gives an adjoint
with distinct degrees. We use the multilinear Weyl estimate of
\cite[Theorem~6.1]{KMPW} and prove a variation bound for the original averages.
\end{abstract}

\begingroup
\small
\linespread{0.94}\selectfont
\tableofcontents
\endgroup

\section{Introduction}
\subsection{Background and motivation}

Let $(X,\mathcal B,\mu,T)$ be an invertible probability preserving system
and write $e(t)=\exp(2\pi i t)$. Fix a bounded observable $f$. A separate exceptional set for each
frequency gives no information at a frequency selected after the initial
point is known. The Wiener--Wintner theorem \cite{WW} resolves this issue
for $e(n\theta)f(T^nx)$ by providing one set of full measure for all
$\theta$.

In his final remarks on pointwise ergodic theorems, Bourgain
\cite[Final remarks, (3)]{Bo} attributes to B.~Weiss the question of
an analogue along arithmetic sets. We study the averages
\begin{equation}\label{eq:ww}
 W_N^{P,\theta}f(x)=\frac1N\sum_{n=1}^N e(n\theta)f(T^{P(n)}x).
\end{equation}
Here the index of the sample determines the modulation. Modulating
instead by the time $P(n)$ gives a different problem. For square sampling
the latter phase leaves a linear phase after differencing, whereas the
phase in \eqref{eq:ww} leaves only a scalar factor.

Bourgain \cite[Theorem~1]{Ba} proved the unweighted pointwise and maximal
estimates. Eisner and Krause \cite{EK} treated fixed frequencies and,
for squares, proved uniform decay on sets of uniformly badly approximable
numbers of upper Minkowski dimension less than $1/16$.
The return-time example of Cuny, Eisner and Farkas \cite{CEF} requires
both simultaneous convergence and a formula for the limit, as their
subsequent note \cite{CEFc} explains. We obtain both assertions and give
the consequence for return indices in \eqref{eq:return}.

The position of the polynomial also distinguishes \eqref{eq:ww} from
the quantitative estimates in \cite{BJT,FK}. In the integer setting
there the phase may be polynomial and the action is taken along the
summation variable. In \eqref{eq:ww} the orbit itself is sampled at
polynomial times, and the map $n\mapsto T^{P(n)}$ need not be an action.
Fornal, Fragkos, Krause, Lacey, Mousavi and Sun \cite{FF} use the prime
itself in both the phase and the iterate.

The van der Corput inequality reduces uniform cancellation in \eqref{eq:ww}
to pointwise estimates for the pair $P(n),P(n+h)$.
Krause, Mirek and Tao \cite[Theorem~1.17]{KMT} proved a pointwise theorem
for a linear and a nonlinear time. Kosz, Mirek, Peluse, Wan and Wright
\cite[Theorem~1.12]{KMPW} treated families of polynomials with distinct
degrees, even for commuting transformations. The pair above has equal
degrees. After taking an adjoint in the trilinear form, the two times become
$P(n+h)-P(n)$ and $-P(n)$. Their degrees are distinct, so the quantitative
Weyl inequality of \cite[Theorem~6.1]{KMPW} applies to the adjoint.
Pointwise convergence itself does not pass to an adjoint. The principal
estimate here concerns the variation of the original averages.

\subsection{Main results}

Write $\mathcal I(T^m)$ for the invariant $\sigma$-algebra of $T^m$, modulo
null sets. The rational factor is $\KK=\bigvee_{s\ge1}\mathcal I(T^{s!})$.
The finite stages are increasing. A bounded function measurable at any one
stage has periodic orbit values almost everywhere.

\begin{theorem}\label{th:ww}
Let $P\in\Q[n]$ be integer-valued on $\Z$ with $\deg P\ge2$, and let
$f\in L^p(\mu)$, $1<p\le\infty$. There is a set of full measure on which
$W_N^{P,\theta}f(x)$ converges for every $\theta\in\R$.
On this set the limit is zero for every irrational $\theta$.
If $\E(f\mid\KK)=0$, then
$$
                 \lim_{N\to\infty}\sup_{\theta\in\R}
                        |W_N^{P,\theta}f(x)|=0
$$
almost everywhere. In general the limit agrees, simultaneously for all
$\theta$, with the limit for $\E(f\mid\KK)$.
\end{theorem}

The same set can be used for all such polynomials by countability.
For a totally ergodic system the limit is $\int f\,d\mu$ at integer
frequencies and zero at every other frequency. In particular, if $\mu(A)>0$
and $n_1(x)<n_2(x)<\cdots$ enumerate the positive integers for which
$T^{P(n)}x\in A$, then for almost every $x$ one has
\begin{equation}\label{eq:return}
 \lim_{J\to\infty}\frac1J\sum_{j=1}^J e(n_j(x)\theta)=0
                      \quad(\theta\notin\Z).
\end{equation}
This supplies the simultaneous limits needed in \cite{CEFc}.

\begin{theorem}\label{th:bilinear}
Let $P,Q\in\Q[n]$ be integer-valued on $\Z$ with $D=\deg P>d=\deg Q\ge1$.
For bounded measurable $f,g$ the averages
\begin{equation}\label{eq:erg}
  \frac1N\sum_{n=1}^N f(T^{P(n)}x)g(T^{P(n)+Q(n)}x)
\end{equation}
converge almost everywhere. Their limit is zero if
$\E(g\mid\KK)=0$ or $\E(f\mid\KK)=0$.
\end{theorem}

For instance the theorem applies to $P(n)=n^2$ and $P(n)+Q(n)=(n+h)^2$
for any fixed positive integer $h$. More generally, two polynomials of
the same degree and leading coefficient with nonconstant difference have
the form in Theorem~\ref{th:bilinear}.
The assertions of both theorems also hold on noninvertible systems
when all times used are nonnegative. Finitely many negative times can
be omitted in a limiting assertion.

We prove the following discrete estimate. For a finite or countable ordered
index set and a path $u=(u_j)$ in a normed space $E$ define
$$
 V^r_E(u)=\sup_j\|u_j\|_E+
 \sup_{j_0<\cdots<j_m}
       \left(\sum_{i=1}^m\|u_{j_i}-u_{j_{i-1}}\|_E^r\right)^{1/r}.
$$
We omit the space subscript for scalars and use a subscript to specify the varying index
when needed. In particular $V^r((u_j))\le3(\sum_j |u_j|^2)^{1/2}$ if $r\ge2$.

\begin{theorem}\label{th:discrete}
Let $P,Q\in\Z[n]$ have degrees $D>d\ge1$ and let $w\in C_c^\infty((0,\infty))$.
For $N=2^j$, $j\ge1$, define
$$
 A_j(f,g)(x)=\frac1N\sum_{n\in\Z} w(n/N)
                      f(x+P(n))g(x+P(n)+Q(n)).
$$
For finitely supported functions on $\Z$,
\begin{equation}\label{eq:target}
 \|V^4_j(A_j(f,g))\|_{\ell^2}
    \lesssim_{P,Q,w}\|f\|_{\ell^\infty}\|g\|_{\ell^2}
                      +\|f\|_{\ell^4}\|g\|_{\ell^4}.
\end{equation}
\end{theorem}

\subsection{Organization}

Section~\ref{sec:weyl} reduces the discrete theorem to rational frequency
bands. Section~\ref{sec:finite} lifts the bands to a finite cyclic group
and estimates the cost of evaluating on the diagonal.
Section~\ref{sec:energy} proves a variation estimate for smoothing a
moving input. Section~\ref{sec:model} estimates that input and completes
the discrete proof. Section~\ref{sec:transfer} gives the ergodic conclusions.

\subsection{Notation}

We use the following conventions.
\begin{itemize}
\item The integers carry counting measure and finite groups carry probability
measure. The Fourier transform on $\Z$ uses $e(-x\xi)$ and $\xi\in\T=\R/\Z$.
Write $|\xi|$ for the distance to zero on $\T$.
\item For a function of $(x,y)$ we use subscripts $x,y$ on norms and operators
to indicate the variables involved. Write $A\lesssim B$ if $A\le CB$
with $C$ independent of the functions, scales and finite groups.
Constants may depend on $P,Q,w$ and fixed smooth cutoffs.
Subscripts indicate additional dependence. We write $A\sim B$ for two-sided
comparison.
\item Estimates for variation can be proved on arbitrary finite intervals
of indices. The infinite version follows by monotone convergence.
\end{itemize}

\section{The adjoint form and the frequency decomposition}\label{sec:weyl}
\subsection{Two estimates from the multilinear circle method}

Let $\Sigma_l$ consist of the elements of $\Q/\Z$ of reduced denominator
at most $2^l$, with $\Sigma_{-1}=\varnothing$. For $l\ge0$ we have
$\#\Sigma_l\le 2^{2l}$. Fix a smooth even function $\eta$ with
$1_{[-1/4,1/4]}\le\eta\le1_{(-1/2,1/2)}$. For a finite set $S\subset\T$
and $M\ge1$ let $\PP_{S,M}$ be the Fourier multiplier with symbol
$$
                   \sum_{\beta\in S}\eta(M(\xi-\beta)),
$$
where the argument $\xi-\beta$ is represented in $[-1/2,1/2)$ before dilation.
Write $\PP_{l,M}$ for $\PP_{\Sigma_l,M}$. We need the estimate
\begin{equation}\label{eq:iw}
 \|\PP_{l,M}f\|_4\lesssim_\epsilon 2^{\epsilon l}\|f\|_4
            \quad(M\ge 2^{24(l+1)},\ M\text{ a power of two})
\end{equation}
for every $\epsilon>0$. This is \cite[Proposition~7.5]{KMPW} in dimension
one with exponent four and the set of fractions in their formula (4.12).
Indeed their cutoff (2.4) may be taken as our $\eta$, chosen to have
compact support inside $(-1/2,1/2)$. Their dyadic scale is
$-\log_2 M$, so condition (7.6) reads $-\log_2 M\le-24(l+1)$.
The loss in (7.7) is $2^{o(l)}$, which is absorbed by the stated
power after increasing the constant at bounded $l$. Subtraction gives the same estimate
on $\Sigma_l\setminus\Sigma_{l-1}$.

We write $C_N$ for a smooth average or, when specified, the full
average with $w=1_{(0,1]}$. For a test function $h$, using a bilinear pairing without conjugation, we have
\begin{equation}\label{eq:adjoint}
 \sum_x A_j(f,g)(x)h(x)=\sum_x f(x)C_N(g,h)(x),\quad
 C_N(g,h)(x)=\frac1N\sum_n w(n/N)g(x+Q(n))h(x-P(n)).
\end{equation}
In particular, the two polynomial shifts in $C_N$ have distinct degrees.

\begin{lemma}\label{le:weyl}
Take $(p_1,p_2,p)=(2,2,1)$ or $(4,2,4/3)$ and $0<\delta<1$.
Suppose that $\widehat g$ vanishes on the union of the arcs of radius
$\delta^{-1}N^{-d}$ about rationals of denominator at most $\delta^{-1}$,
or that $\widehat h$ vanishes on the corresponding arcs with $D$ in place
of $d$. For $g\in\ell^{p_1}\cap\ell^2$, $h\in\ell^2$ and some $c>0$,
\begin{equation}\label{eq:weyl}
 \|C_N(g,h)\|_p\lesssim(\delta^c+N^{-c})\|g\|_{p_1}\|h\|_2 .
\end{equation}
This holds also for the unweighted average over $1\le n\le N$.
\end{lemma}

\begin{proof}
We first transfer the estimate above the endpoint. For either ordering
of the input exponents $4,2$, apply \cite[Theorem~6.1]{KMPW} on $\Z^2$
to the full average in its last assertion. In the notation of (4.1)--(4.4)
there, the shifts $-P_i(n)e_i$ have $P_1=-Q$ and $P_2=P$.
Their degrees are strictly increasing. We take $C_1=C_2=1$ in that theorem.
Equations (4.10)--(4.12) give precisely the two arc sizes in our hypothesis.
We initially impose square summability on each input so that the indicated
partial Fourier transform is defined. We use only the output exponent
$4/3$ at this step and give the endpoint argument separately below.

Assume $\delta<1/4$, since otherwise H\"older suffices. Choose a nonzero
Schwartz function $b$ on $\R$ with compactly supported Fourier transform
and write $b_L(u)=b(u/L)$. Apply the two-dimensional estimate at $2\delta$
to $b_L(x_1)g(x_1+x_2)$ and $b_L(x_1)h(x_1+x_2)$. The partial Fourier
support in the first variable of the first function is enlarged by at most
$O(1/L)$ from that of $g$. The partial Fourier support in the second
variable of the second function stays inside the support for $h$. Thus
the required vanishing holds for $L$ sufficiently large at fixed $N,\delta$.
In the output replace $b_L(x_1+Q(n))$ by $b_L(x_1)$. After division
by $L^{1/p}$ the error tends to zero by H\"older and continuity of translation
under rescaling, since only finitely many $n$ occur.
Summing in the independent variables $x_1,x_1+x_2$ and letting $L\to\infty$
leaves a factor $\|b^2\|_{L^p(\R)}$ on the left and
$\|b\|_{L^{p_1}(\R)}\|b\|_{L^2(\R)}$ on the right.
This proves the unweighted estimate with output exponent $4/3$.
Denote its decay exponent, valid for both orderings, by $c_0>0$.

\medskip
\noindent\textit{Passage to the endpoint.}
We give the details for the two shifts used here. This avoids interpolation
on a class defined by a spectral restriction.
Let $u$ be the input with the indicated Fourier vanishing, $v$ the other
input, and write the two shifts in this order as $A(n),B(n)$.
Thus $B-A$ has degree $D$ in either ordering. Set
$\tau=\max(\delta,N^{-1})$ and $L=N^D$. It suffices to treat small $\tau$.
Partition the output into intervals $I_j=[jL,(j+1)L)\cap\Z$.
On $I_j$ the arguments of both inputs lie in
$I_j^*=\{x:|x-jL|\le C L\}$ for a constant depending only on the polynomials.
Take $v_j=1_{I_j^*}v$ and $u_j(x)=b(x/L-j)u(x)$,
where now $b\in C_c^\infty(\R)$ equals one on $[-C,C]$.

Let $\widehat b_\tau(t)=\widehat b(t)\eta(4\tau t)$, with the Fourier
transform on $\R$. For every $a>0$,
$$
 |b(t)-b_\tau(t)|\lesssim_a \tau^a(1+|t|)^{-2}.
$$
Indeed the Fourier transform of the difference and its derivatives
through order two have $L^1$ norm $O_a(\tau^a)$ by rapid decay.
Writing $\widetilde u_j(x)=b_\tau(x/L-j)u(x)$, we obtain
$$
 \sum_j\|\widetilde u_j\|_2^2\lesssim\|u\|_2^2,\quad
 \sum_j\|u_j-\widetilde u_j\|_2^2\lesssim_a \tau^{2a}\|u\|_2^2 .
$$
By periodizing the rescaled Fourier transform, multiplication enlarges
the frequency support by at most $1/(8\tau L)$. Thus $\widetilde u_j$
still vanishes on the required arcs at parameter $2\tau$, since
$\deg A\le D$. Replacing $u_j$ by $\widetilde u_j$ on all intervals
costs $O_a(\tau^a\|u\|_2\|v\|_2)$ in $\ell^1$, by the unrestricted
bilinear bound and Cauchy--Schwarz in $j$.

Choose $0<\lambda<\min(c_0,1)$. Split $v_j$ at height
$\tau^{-\lambda}L^{-1/2}\|v_j\|_2$ into its small and large parts $v_j',v_j''$.
The small part has $\ell^4$ norm at most
$\tau^{-\lambda/2}L^{-1/4}\|v_j\|_2$. Apply the preceding $4/3$ estimate
with the restricted input in $\ell^2$, and use H\"older on $I_j$.
The resulting bound in $\ell^1(I_j)$ is
$$
 C\tau^{c_0-\lambda/2}\|\widetilde u_j\|_2\|v_j\|_2 .
$$
For the large part change variables to $x+A(n)$. The $\ell^1$ bound
by absolute values and Cauchy--Schwarz is
$$
 \|\widetilde u_j\|_2
 \left\|\frac1N\sum_{n=1}^N |v_j''|(\,\cdot+B(n)-A(n))\right\|_2 .
$$
Set $\theta=\tau^{\lambda/4}$. Outside the arcs of radius
$\theta^{-1}/L$ with denominators at most $\theta^{-1}$, the one-polynomial
case of \cite[Theorem~6.1]{KMPW} at exponent two gives a bound
$O(\theta^{c_1})\|v_j\|_2$ for the corresponding Fourier part, since
$N^{-1}\le\theta$. On the arcs use Plancherel, their total measure
$O(\theta^{-3}/L)$, and
$\|v_j''\|_1\le\tau^\lambda L^{1/2}\|v_j\|_2$. The contribution is
$O(\theta^{-3/2}\tau^\lambda)\|v_j\|_2$. Both powers of $\tau$ are
positive. Summing by Cauchy--Schwarz in $j$ and using the bounded
overlap of $I_j^*$ proves \eqref{eq:weyl} at $p=1$ for full averages.

Summation by parts expresses the weighted sum in terms of averages of
lengths comparable to $N$, with total coefficient mass bounded in terms
of $w$. Increasing $\delta$ by a fixed factor depending on the support of
$w$ accommodates all these lengths.
\end{proof}

\subsection{A bound on finite cyclic groups}

Let $C=\Z/L\Z$ and identify its dual with the subgroup of $\T$ annihilated
by $L$. For $H\subset\widehat C$ write $\Pi_H$ for orthogonal Fourier
projection. Define
\begin{equation}\label{eq:finite}
 B(U,V)(y)=\E_{u\in C}U(y+P(u))V(y+P(u)+Q(u)),\quad B_H=\Pi_H B .
\end{equation}
The integer coefficients make these translations well defined on $C$.

\begin{lemma}\label{le:cyclic}
Let $R\ge1$. If all the frequencies of $V$ have denominator larger than
$R/2$, or if all the elements of $H$ have denominator larger than $R/2$,
then
\begin{equation}\label{eq:decay}
       \|B_H(U,V)\|_{2,C}\lesssim R^{-c}\|U\|_{4,C}\|V\|_{4,C}
\end{equation}
for some $0<c\le1$. Without either restriction we have the same bound
with $R^{-c}$ replaced by one.
\end{lemma}

\begin{proof}
The unrestricted bound follows by averaging H\"older's inequality.
For $R>8$, test against a function with frequencies in $-H$. The adjoint
identity \eqref{eq:adjoint} on $C$ reduces the assertion to
\eqref{eq:weyl} with $p_1=4,p_2=2$ for complete averages on $C$.
To see the latter estimate, lift $V$ and the test function periodically to
$\Z$ and multiply each by $b_M$ as in Lemma~\ref{le:weyl}.
Set $\delta=4/R$. The restricted finite spectrum is at positive distance
from every rational of denominator at most $R/4$. For $N$ sufficiently
large and then $M$ sufficiently large the required arcs are disjoint
from its $O(1/M)$ enlargement. Apply the unweighted estimate,
divide by $M^{1/p}$ and let $M$ tend to infinity at fixed $N$.
The normalized sums for periodic functions converge by Riemann sums
on each residue class, and shifts of the cutoff can again be dropped
in the limit. Finally let $N$ tend to infinity through multiples of $L$.
The periodic averages are then exactly the complete averages.
\end{proof}

\subsection{A telescoping sum over rational denominators}

Write $K=1000(D+1)$ and discard the finitely many $j<K$ using H\"older.
For $0\le l\le l_j=\lfloor j/K\rfloor-1$ write
$$
        R=2^l,\quad k=j-l,\quad M=2^k=N/R.
$$
Define $A_{j,l}$ by replacing $g,h$ in \eqref{eq:adjoint} by
$\PP_{l,M^d}g,\PP_{l,M^D}h$. These projections are contractions on
$\ell^2$ since the arcs are disjoint. At $l=l_j$ we have
$$
 \|A_j(f,g)-A_{j,l}(f,g)\|_2
      \lesssim 2^{-c' j}\|f\|_\infty\|g\|_2
$$
for some $c'>0$. Indeed, expand the difference by replacing $g$ and then
$h$. The difference in either variable vanishes on the arcs of
Lemma~\ref{le:weyl} for $\delta=8/R$ when $R>8$.
Use $p=1$ there and pair with $f$.
The remaining small values of $R$ concern only boundedly many indices.
The errors sum absolutely in $\ell^2$.

Expand $A_{j,l_j}$ as $A_{j,0}$ plus the successive differences.
For $l\ge1$ pass from $A_{j,l-1}$ to $A_{j,l}$ by changing one cutoff at
a time in the following table. The entries specify the projections in
\eqref{eq:adjoint} after each change.
$$
\begin{array}{c|cc}
 & g & h\\ \hline
\text{initial}& \PP_{l-1,(2M)^d}&\PP_{l-1,(2M)^D}\\
\text{(i)}& \PP_{l,(2M)^d}&\PP_{l-1,(2M)^D}\\
\text{(ii)}& \PP_{l,(2M)^d}&\PP_{l,(2M)^D}\\
\text{(iii)}& \PP_{l,M^d}&\PP_{l,(2M)^D}\\
\text{(iv)}& \PP_{l,M^d}&\PP_{l,M^D}
\end{array}
$$
We estimate the variation over $j\ge K(l+1)$ of each difference from the
previous row. Extending these sequences by zero to earlier indices costs
at most one additional supremum.

In (iii), let $g_j^\circ=(\PP_{l,M^d}-\PP_{l,(2M)^d})g$.
This function satisfies the vanishing hypothesis in Lemma~\ref{le:weyl}
with $\delta=2^{d+3}/R$ for large $R$. For fixed $l$ the annuli at a
given center have bounded overlap as $j$ varies. All the annuli at different
centers are disjoint because $M\ge2^{(K-1)(l+1)}$.
Thus $\sum_j\|g_j^\circ\|_2^2\lesssim\|g\|_2^2$ by Plancherel.
The $\ell^2$ norm of the $j$th output difference is at most
$C R^{-c}\|f\|_\infty\|g_j^\circ\|_2$.
The square sum dominates the variation and gives a summable bound in $l$.
In (iv) the annulus is on the dual test function. The same square sum
argument would require control of different tests at different scales.
We handle this term together with (i) and (ii) below.

\section{A finite group model and the diagonal}\label{sec:finite}
\subsection{Lifting the major arcs}

The differences in (i), (ii), (iv), and the initial term $A_{j,0}$
have multipliers in $g,h$ of the form
$$
 \sum_{\beta\in S}\psi(M^d(\xi-\beta)),\quad
 \sum_{\alpha\in H}\phi(M^D(\xi-\alpha)).
$$
The sets $S,H$ are $\Sigma_l,\Sigma_{l-1}$ or
$\Sigma_l\setminus\Sigma_{l-1}$. Both are symmetric.
The functions $\psi,\phi$ are fixed smooth even cutoffs supported in
$(-1/2,1/2)$. In (i) the set $S$ consists of denominators larger than
$R/2$, and in (ii) this holds for $H$. In (iv) we have
$\phi(u)=\eta(u)-\eta(2^D u)$, supported away from zero.
For $A_{j,0}$ both sets consist of zero.

Fix $l$ and let $L$ be the least common multiple of the integers up to $R^2$.
Take $C=\Z/L\Z$. Use $W=2^{100(l+1)}$ and lift the functions to $\Z\times C$
by setting
\begin{equation}\label{eq:lift}
\begin{aligned}
 F(x,y)&=\sum_{\gamma\in\Sigma_{2l}} e(\gamma y)
           \PP_{\{0\},W}(e(-\gamma\,\cdot)f)(x),\\
 G(x,y)&=\sum_{\beta\in S} e(\beta y)
           \PP_{\{0\},W}(e(-\beta\,\cdot)g)(x).
\end{aligned}
\end{equation}
For every $\epsilon>0$,
\begin{equation}\label{eq:liftbounds}
       \|F\|_{4,x,y}\lesssim_\epsilon R^\epsilon\|f\|_4,\quad
       \|G\|_{4,x,y}\lesssim_\epsilon R^\epsilon\|g\|_4 .
\end{equation}
Indeed, expand the fourth power of $|F|$. Integration in $y$ retains
only terms whose signed sum of four rational centers is zero modulo one.
The same happens on replacing $y$ by $x\bmod L$ and summing in $x$.
Every nonzero such sum has distance at least $R^{-8}$ from the integers,
whereas the product of the four factors in $x$ has Fourier support of
radius at most $2/W$. Consequently $\|F\|_{4,x,y}=\|\PP_{2l,W} f\|_4$.
Apply \eqref{eq:iw}, with the exponent adjusted, and use the same argument
on the smaller set $S$ for $G$. This uses only separation of sums of four
centers, with no requirement that $W$ exceed $L$.

Let $U_{j,t},S_{j,t}$ be the multipliers in $x$ with respective symbols
$$
           \phi(M^D\xi)e(P(Nt)\xi),\quad
           \psi(M^d\xi)e(Q(Nt)\xi).
$$
The real arguments in these exponentials are used on the indicated
neighborhoods of zero. With $B_H$ acting in the second variable define
\begin{equation}\label{eq:model}
          Z_j(x,y)=\int w(t)\,
               U_{j,t} B_H(F,S_{j,t}G)(x,y)\,dt .
\end{equation}

\begin{lemma}\label{le:model}
The corresponding term in the decomposition differs from
$Z_j(x,x\bmod L)$ by a function of $\ell^2_x$ norm at most
$C_{P,Q,w} R^{6+D}N^{-1}\|f\|_\infty\|g\|_2$.
\end{lemma}

\begin{proof}
In the right side of \eqref{eq:adjoint}, isolate frequencies $\beta$ of
$g$ and $\alpha$ of $h$. After demodulation denote the low frequency
pieces by $g_\beta,h_\alpha$, including their $\psi,\phi$ cutoffs.
Apart from the factor $e((\alpha+\beta)x)f(x)$ the relevant term is
$$
 \frac1N\sum_n e(\beta Q(n)-\alpha P(n))w(n/N)
                       g_\beta(x+Q(n)) h_\alpha(x-P(n)).
$$
Evaluate the demodulated functions at real arguments by Fourier inversion
over $[-1/2,1/2)$. Replace the last display by
\begin{equation}\label{eq:riemann}
 \E_{u\in C} e(\beta Q(u)-\alpha P(u))
      \int w(t)g_\beta(x+Q(Nt))h_\alpha(x-P(Nt))\,dt .
\end{equation}
The periodic phase has a period $q$ dividing $L$ with $q\le R^2$,
given by the least common multiple of the two denominators.
On each residue class the Riemann sum has mesh $q/N$. For a differentiable
compactly supported function with values in $\ell^1_x$, its error is
bounded by the mesh times the integral of the norm of its derivative,
by integrating the fundamental theorem of calculus on each mesh interval.
The translated functions have the same $\ell^2$ norm on the integer sample
points as before translation, by Plancherel. Differentiation in $t$ costs
at most a fixed multiple of $N^d M^{-d}$ on $g_\beta$ and $N^D M^{-D}$
on $h_\alpha$, since $t$ ranges over a fixed compact set. Thus the error
in $\ell^1_x$ is $O((q/N)(1+R^d+R^D)\|g\|_2\|h\|_2)$ including the
derivative of $w$. There are at most $R^4$ center pairs.

When summing the product with $e((\alpha+\beta)x)f(x)$, only frequencies of
$f$ within $1/(4W)$ of $\gamma=-\alpha-\beta$ occur, by the supports of
$g_\beta,h_\alpha$ and $M\ge2^{(K-1)(l+1)}$. This $\gamma$ belongs to
$\Sigma_{2l}$. Thus the cutoff in \eqref{eq:lift} preserves the pairing
exactly. Transposing the translation of $h_\alpha$ gives the positive sign
in $U_{j,t}$. The coefficient of the product of the $\gamma$ and $\beta$
characters in \eqref{eq:finite} is
$$
              \E_u e((\gamma+\beta)P(u)+\beta Q(u)),
$$
as in \eqref{eq:riemann}. Its output frequency $\gamma+\beta=-\alpha$
is selected by $\Pi_H$ and evaluation on the diagonal restores the output
modulation. This proves the asserted identity up to the summed error.
\end{proof}

\subsection{The cost of diagonal evaluation}

Set $\HH=L^2(C)$. We write $V^r_{\HH}(v_j(x,\cdot))$ for variation in
the Hilbert norm in $y$, evaluated at $x$.

\begin{lemma}\label{le:diagonal}
Suppose $v_j$ has $y$ spectrum in $H$ and $x$ spectrum in
$[-1/(4W),1/(4W)]$. For $2<r<4$,
\begin{equation}\label{eq:diag}
 \|V^4_j(v_j(x,x))\|_{2,x}
      \lesssim_r R^{2-4/r}\|V^r_{\HH}(v_j(x,\cdot))\|_{2,x}.
\end{equation}
Also, for any path $u_j$ in $\HH$ with spectrum in $H$,
\begin{equation}\label{eq:ent}
       \|\sup_j |u_j(y)|\|_{2,y}\lesssim (1+l)V^2_{\HH}(u_j).
\end{equation}
\end{lemma}

\begin{proof}
First consider a measure on the integers with weights
$\omega_W(x-z)=W^{-1}(1+|x-z|^2/W^2)^{-1}$ for fixed $z\in\Z$.
A vector $u$ with spectrum in $H$ satisfies
$$
 \sum_x\omega_W(x-z)|u(x\bmod L)|^2\lesssim\|u\|_{\HH}^2,\quad
                     \sup_y|u(y)|\le R\|u\|_{\HH}.
$$
For the first bound, expand the square. The diagonal contribution is bounded
by the total mass times $\|u\|_{\HH}^2$. Each off-diagonal entry in the
resulting matrix is $O((1+W/R^2)^{-2})$ by Poisson summation, since distinct
frequencies are separated by $R^{-2}$.
The row sums are bounded as $\#H\le R^2$. The second estimate follows by
Cauchy--Schwarz. Both estimates hold also for probability measure on $C$.

Normalize a finite path $u_j$ by $V^r_{\HH}(u_j)=1$. Approximate it to
accuracy $2^{-m}$ in $\HH$ by successive constant pieces, starting a new
piece at the first value more than $2^{-m}$ from the current representative
and using that value as the new representative. This gives at most
$1+2^{mr}$ pieces. Differences of consecutive approximations have
$O(2^{mr})$ pieces, each of norm $O(2^{-m})$, including the first
approximation at $m=0$. At each point the scalar four-variation is bounded
by three times the $\ell^4$ norm of the piece values.
Its weighted $L^2$ norm at level $m$ is therefore at most a constant times
$$
            \min\{2^{m(r/2-1)},R\,2^{m(r/4-1)}\}.
$$
For the first estimate enlarge the fourth-power norm to the second-power
norm before summing in $x$. For the second use the pointwise bound on
each piece. Splitting the sum at $2^{mr/4}=R$ gives $O_r(R^{2-4/r})$.
For $r=2$, the same sum on $C$ costs $O(1+l)$, proving \eqref{eq:ent}.

Finally reproduce $v_j$ in the $x$ variable by convolution with a kernel
$\kappa_W$ bounded by a constant times $\omega_W$ whose multiplier equals
one on the stated support. One may use the kernel of $\PP_{\{0\},W}$.
The triangle inequality for variation and Cauchy--Schwarz bound the square
of the left side of \eqref{eq:diag} by a constant times
$$
              \sum_z\sum_x \omega_W(x-z)\,[V_j^4(v_j(z,x))]^2 .
$$
In this formula $v_j(z,x)$ means $v_j(z,x\bmod L)$, so the path
to which the weighted estimate applies is independent of the integration
variable $x$. Applying the estimate at each fixed $z$ proves \eqref{eq:diag}.
\end{proof}

\section{Smoothing a moving input}\label{sec:energy}
\subsection{Shifted square functions}

All operators in this section act in $x$. Write $P_m$ for the multiplier
$\eta(2^m\xi)$ when $m\ge0$, and set $P_m=I$ for $m<0$.
For a smooth function $\psi$ supported in $(-1/2,1/2)$ and real shifts
$|b_k|\le B_*$ let $L_k$ have symbol
$$
       \psi(2^{dk}\xi)e(b_k 2^{dk}\xi)-\psi(0)\eta(2^{dk}\xi).
$$
We use the bound
\begin{equation}\label{eq:sq}
    \norm{\left(\sum_{k\ge1}|L_k g|^2\right)^{1/2}}_4
             \lesssim_\psi (1+\log(2+B_*))\|g\|_4 .
\end{equation}

\begin{proof}[Proof of \eqref{eq:sq}]
Take an arbitrary finite signed sum. Its multiplier has modulus at most
a constant times $1+\log(2+B_*)$. For $2^{dk}|\xi|\le (1+B_*)^{-1}$
sum the bounds $O((1+B_*)2^{dk}|\xi|)$ using the cancellation at zero.
Only logarithmically many other summands can be nonzero.

Each kernel $K_k$ is the difference of two dilates of Schwartz functions
at scale $s=2^{dk}$, one translated by $-b_k s$. For an integer $h\ne0$,
sum $|K_k(x-h)-K_k(x)|$ over $|x|>3|h|$.
The derivative estimate gives $O(|h|/s)$ for $s\ge |h|$.
For $s\le |h|/(1+B_*)$, the translated center stays within $|h|$ of zero
and the kernel tails give $O(s/|h|)$. On each intermediate scale the
$\ell^1$ norms are bounded. Summing gives the same logarithmic bound
for the H\"ormander condition, including the adjoint kernels.

After division by $1+\log(2+B_*)$, the signed sums and their adjoints
are bounded on $\ell^2$ and of weak type $(1,1)$ uniformly.
Indeed, for the latter assertion perform the dyadic Calder\'on--Zygmund
decomposition on $\Z$ at height $\lambda$. The fourfold enlargements of
the bad intervals have total length $O(\|g\|_1/\lambda)$.
Off them use the zero sums of the bad parts and the kernel difference
bound. The good part has squared $\ell^2$ norm $O(\lambda\|g\|_1)$.
Interpolation at $4/3$, duality and the Khintchine inequality yield
\eqref{eq:sq}.
\end{proof}

The same bound holds on $\Z\times C$ by applying it for each $y$.
We also use the $\ell^4$ square function bounds for differences of $P_m$
at fixed separated indices. These follow by the same proof with $d=1$
and unshifted annular multipliers. The boundedly many initial terms at
negative indices are controlled by the uniform kernel bounds.

\subsection{An estimate for projected paths}

The sequence to be smoothed will have two useful bounds in different
orders of summation. Its total variation before projection is controlled
pointwise in $y$. After projection we gain a power of $R$ in a supremum.
Keeping the projection on just one side of a scalar product allows us to
use both estimates.

Let $V_k^0$ be functions on $\Z\times C$ over a finite interval of positive
integers $k$. Set $V_k=\Pi_H V_k^0$ and define
\begin{equation}\label{eq:cost}
 A=\norm{\sup_k |V_k^0|+\sum_k|V_{k+1}^0-V_k^0|}_{2,x,y},\quad
 S_*=\norm{\sup_k |V_k|}_{2,x,y},\quad
 E_*=(S_*^2+A S_*)^{1/2}.
\end{equation}
For each common integer translate of the dyadic grid in $x$, let
$E_k$ be conditional expectation on intervals of length $2^{Dk}$.
Let $J_*$ bound the $\ell^2_x$ norm of the Hilbert two-variation of the
partial sums of
\begin{equation}\label{eq:drift}
                    E_{k+1}(V_{k+1}-V_k)
\end{equation}
for every such translate, starting at zero.
For a smooth $\phi$ supported in $(-1/2,1/2)$ and $|b_k|\le B_*$ let
$T_k$ have symbol $\phi(2^{Dk}\xi)e(b_k2^{Dk}\xi)$.

\begin{lemma}\label{le:path}
For every $r>2$,
\begin{equation}\label{eq:path}
     \|V^r_{\HH}(T_k V_k)\|_{2,x}
          \lesssim_{\phi,r} (1+\log(2+B_*))E_*+J_* .
\end{equation}
When $\phi$ vanishes near zero, we have the stronger estimate
\begin{equation}\label{eq:ann}
     \left(\sum_k\|T_k V_k\|_{2,x,y}^2\right)^{1/2}
                    \lesssim_\phi E_* .
\end{equation}
\end{lemma}

\begin{proof}
First we show, uniformly in $m\in\Z$, that
\begin{equation}\label{eq:energy}
 \sum_k\int_{\{2^{m-1}<2^{Dk}|\xi|\le 2^m\}}
             \|\widehat V_k(\xi,\cdot)\|_{\HH}^2\,d\xi\lesssim E_*^2 ,
\end{equation}
where the transform is in $x$. Choose a smooth even cutoff $\rho$ equal
to one on $[-1,1]$, supported on $[-2,2]$, nonincreasing on the positive
axis. Write $A_k$ for the multiplier $\rho(2^{Dk-m}\xi)$.
Since $D\ge2$, the symbol of $A_k-A_{k+1}$ dominates the indicator in
\eqref{eq:energy}. The absolute values of the kernels of $A_k$ give
convolutions dominated by a constant times the Hardy--Littlewood maximal
operator $\mathcal M$ in $x$. At scales where the multiplier meets
the endpoints of $[-1/2,1/2]$, it is either constant or has uniformly
bounded piecewise second derivative and matching endpoint values.
Two integrations by parts give a kernel bound $O((1+|x|)^{-2})$
in the latter case. The other scales have the usual dilated Schwartz bounds.

Sum $\ip{V_k}{(A_k-A_{k+1})V_k}$ by telescoping.
The endpoint terms cost $O(S_*^2)$. For an interior term use
self-adjointness and commutation with $\Pi_H$ to obtain
\begin{equation}\label{eq:project}
 \ip{V_{k+1}}{A_{k+1}V_{k+1}}-\ip{V_k}{A_{k+1}V_k}
  =\operatorname{Re}\ip{V_{k+1}^0-V_k^0}{A_{k+1}(V_{k+1}+V_k)}.
\end{equation}
The scalar products are on the whole product space. On summing absolute
values the first factor costs $A$ in \eqref{eq:cost}, while the second
is bounded pointwise by a multiple of $\mathcal M(\sup_k|V_k|)$.
The maximal inequality and Cauchy--Schwarz prove \eqref{eq:energy}.
This gives \eqref{eq:ann} by Plancherel, since a fixed annulus requires only
boundedly many $m$ and translation does not change the norm.

Next let $Y_k=E_k V_k$. We have
$$
 Y_{k+1}-Y_k=(E_{k+1}-E_k)V_k+E_{k+1}(V_{k+1}-V_k).
$$
Reading the indices in decreasing order, the first terms form martingale
differences. By the projection identity for conditional expectations,
$$
 \sum_k\|(E_{k+1}-E_k)V_k\|_2^2
     =\sum_k(\|E_k V_k\|_2^2-\|E_{k+1}V_k\|_2^2)\lesssim E_*^2 .
$$
The last estimate is the same telescoping computation as
\eqref{eq:project}, with $A_{k+1}$ replaced by $E_{k+1}$ and the dyadic
maximal operator in place of $\mathcal M$.
L\'epingle's martingale variation inequality, in the unweighted case of
\cite[Theorem~1.1]{ZK}, bounds the $L^2$ norm of the $r$-variation of
the martingale partial sums by $O_r(E_*)$. Apply the probability space
inequality on each coarsest interval with normalized measure and sum the
squares. For $\HH$-valued differences, apply the scalar inequality to
real and imaginary parts in an orthonormal basis and use
$\ell^r_k(\ell^2_i)\le\ell^2_i(\ell^r_k)$ in norm.
Reversing the order of a path leaves its variation seminorm unchanged.
The remaining partial sums cost at most $J_*$ by \eqref{eq:drift}.
Together with the initial value, bounded in $L^2$ by $S_*$, this gives
$$
                  \|V^r_{\HH}(Y_k)\|_{2,x}\lesssim_r E_*+J_* .
$$

Average over common translates of the grid by all integers modulo the
length of a coarsest interval. For $s=2^{Dk}$, conditional expectation
becomes convolution by $s^{-1}(1-|n|/s)_+$, with multiplier
$p_s(\xi)=|\sin(\pi s\xi)/(s\sin(\pi\xi))|^2$. The same variation bound
holds by convexity. The difference between the multiplier of $T_k$
and $\phi(0)p_s$ on the band in \eqref{eq:energy} is bounded by a constant
times
$$
 \begin{cases}
  \min\{1,(1+B_*)2^m\} & m\le0,\\
  2^{-2m} & m>0 .
 \end{cases}
$$
For the first line use smoothness at zero, and for the second use
$|\sin(\pi\xi)|\ge2|\xi|$.
The difference contributes at most its square function norm times three
to the variation. Apply \eqref{eq:energy} and sum in $m$ to obtain
\eqref{eq:path}.
\end{proof}

\section{Variation of the model averages}\label{sec:model}
\subsection{The two estimates on the input}

We now prove the estimates for \eqref{eq:model}. Write
$$
 J=\|F\|_{4,x,y}\|G\|_{4,x,y},\quad
 \sigma=\begin{cases}
 R^{-c} &\text{in (i) and (ii)},\\
 1 &\text{in (iv) and for }A_{j,0},
 \end{cases}
$$
using $c$ from Lemma~\ref{le:cyclic}. Thus for every $U,V$ with the
$y$ spectrum of $V$ in $S$,
\begin{equation}\label{eq:bnd}
              \|B_H(U,V)\|_{2,C}\lesssim\sigma\|U\|_{4,C}\|V\|_{4,C}.
\end{equation}
Projection here acts on $y$, and all subsequent multipliers and conditional
expectations in $x$ preserve the $y$ spectrum of $G$.

With $k=j-l$ and $M=2^k$, first consider
$$
               T_k B_H(F,P_{dk} G)
$$
for the operators of Lemma~\ref{le:path}. Define
$$
 \Delta_m=P_m-P_{m+1},\quad\Delta'_m=P_{m-2}-P_{m+4}\quad(m\ge0),
$$
and set $\Delta_{-1}=I-P_0$, $\Delta'_{-1}=I-P_4$.
Write $F_m=\Delta'_m F$ and $G_m=\Delta_m G$.
There is an exact identity
\begin{equation}\label{eq:telescope}
\begin{aligned}
 T_k B_H(F,P_{dk}G)&=T_k V_k,\quad V_k=\Pi_H V_k^0,\\
 V_k^0&=B(F,G)-\sum_{-1\le m<dk}B(F_m,G_m).
\end{aligned}
\end{equation}
Indeed, expand $I-P_{dk}$ in the $\Delta_m$.
For $0\le m<dk$ the $x$ frequency of $G_m$ has modulus between
$2^{-m}/8$ and $2^{-m}/2$. Since $T_k$ restricts the output to frequencies
of modulus at most $2^{-Dk}/2$, the matching frequency of $F$ has modulus
between $2^{-m}/16$ and $2^{-m}$. Here we used $D>d$ and $k\ge100$.
The multiplier $\Delta'_m$ equals one throughout this region.
For $m=-1$ the frequency of $G_m$ has modulus at least $1/4$, so the
matching frequency is outside the support of $P_4$.

We check the hypotheses of Lemma~\ref{le:path} for \eqref{eq:telescope}.
With its notation we will prove
\begin{equation}\label{eq:bounds}
       A\lesssim J,\quad S_*\lesssim(1+l)\sigma J,\quad J_*\lesssim\sigma J.
\end{equation}
For the first estimate use the pointwise bound
$$
  \sum_m |B(F_m,G_m)|\le
       B\left(\left(\sum_m |F_m|^2\right)^{1/2},
              \left(\sum_m |G_m|^2\right)^{1/2}\right).
$$
It follows by Cauchy--Schwarz inside the average in $u$.
H\"older and the square function estimates of Section~\ref{sec:energy}
bound its $L^2_{x,y}$ norm by a constant times $J$.
The first term of $V_k^0$ is bounded by H\"older as well.
In this argument the sum of absolute values precedes the $L^2_y$ norm.

For the other two estimates we use a consequence of \eqref{eq:bnd}.
For any finite family $U_i,V_i$ on $C$, with the spectrum of each $V_i$
contained in $S$, we have
\begin{equation}\label{eq:rad}
 \norm{\sum_i B_H(U_i,V_i)}_{\HH}\lesssim \sigma
 \norm{\left(\sum_i |U_i|^2\right)^{1/2}}_{4,C}
 \norm{\left(\sum_i |V_i|^2\right)^{1/2}}_{4,C}.
\end{equation}
Use the same independent signs on both inputs, take expectation to keep
only the diagonal, and apply \eqref{eq:bnd}, Cauchy--Schwarz and the
fourth moment Khintchine inequality.
For pairwise disjoint index sets $I_\nu$, the square sum over $\nu$
of the left side restricted to $i\in I_\nu$ is bounded by the square
of the full right side up to a fixed constant.
Indeed, use Cauchy--Schwarz in $\nu$ on the two squared norms and observe
that
$$
    \sum_\nu \E_{y\in C}\left(\sum_{i\in I_\nu}|U_i(y)|^2\right)^2
       \le \E_{y\in C}\left(\sum_i |U_i(y)|^2\right)^2 .
$$

Apply this disjoint interval bound at fixed $x$ to $F_m,G_m$.
Differences of the path $V_k$ over successive intervals are sums over
disjoint ranges of $m$. The bound is independent of the ranges, so taking
the supremum over partitions at each $x$ and then using H\"older in $x$
gives
$$
              \|V^2_{\HH}(V_k)\|_{2,x}\lesssim \sigma J ,
$$
including $B_H(F,G)$ by \eqref{eq:bnd}. The second estimate of
\eqref{eq:bounds} follows from \eqref{eq:ent}.

To estimate the drift \eqref{eq:drift}, its $k$th term up to sign is
$$
              \sum_{dk\le m<d(k+1)} E_{k+1} B_H(F_m,G_m).
$$
Write $k(m)=\lfloor m/d\rfloor$. For each fixed $x$ let $\pi_{m,x}$ be
the uniform probability on the cell containing $x$ for $E_{k(m)+1}$.
Apply \eqref{eq:rad} with index $(m,z)$ and inputs
$$
        \pi_{m,x}(z)^{1/2}F_m(z,\cdot),\quad
        \pi_{m,x}(z)^{1/2}G_m(z,\cdot).
$$
Once again disjoint intervals of the drift give disjoint index sets.
Thus the two-variation in $\HH$ of the partial sums is bounded at $x$
by a constant times
$$
 \sigma
 \norm{\left(\sum_m E_{k(m)+1}|F_m|^2\right)^{1/2}}_{4,C}
 \norm{\left(\sum_m E_{k(m)+1}|G_m|^2\right)^{1/2}}_{4,C}.
$$
Here the sums run over the indices of the drift. By duality and Doob's
maximal inequality,
$$
 \norm{\sum_m E_{k(m)+1}|F_m|^2}_{2,x,y}
       \lesssim \norm{\sum_m |F_m|^2}_{2,x,y},
$$
since, for a nonnegative test $h$ of norm one in $L^2_{x,y}$, we have
$$
 \sum_m\int h E_{k(m)+1}|F_m|^2
 \le \int \sup_k(E_k h)\sum_m |F_m|^2
 \le 2\left\|\sum_m |F_m|^2\right\|_{2,x,y}.
$$
All the expectations in this inequality must use the same grid translate. The same estimate applies to
$G_m$. This proves the third bound in \eqref{eq:bounds} uniformly in
the grid translate.

\subsection{Including the shifted input}

Allow inner and outer shifts $b'_k,b_k$ with moduli at most $B_*$.
Let $L_k$ be as in \eqref{eq:sq}, with shift $b'_k$, so that
$L_k+\psi(0)P_{dk}$ has multiplier $\psi(2^{dk}\xi)e(b'_k2^{dk}\xi)$.
The error from $L_k$ satisfies
\begin{equation}\label{eq:error}
 \left(\sum_k\|B_H(F,L_kG)\|_{2,x,y}^2\right)^{1/2}
           \lesssim \sigma(1+\log(2+B_*)) J .
\end{equation}
To prove this, insert independent signs in the second input, use
orthogonality in the squared output norm and apply \eqref{eq:bnd}.
The expected square of $\|\sum_k\varepsilon_k L_k G\|_{4,x,y}$
is at most a constant times
$\|(\sum_k|L_kG|^2)^{1/2}\|_{4,x,y}^2$, by the fourth moment bound.
Apply \eqref{eq:sq}. The outer multipliers are uniformly bounded on $L^2$,
so \eqref{eq:error} controls their contribution to variation.

Let $Y_k=T_k B_H(F,(L_k+\psi(0)P_{dk})G)$. Combining
\eqref{eq:bounds}, \eqref{eq:telescope} and \eqref{eq:path} gives
\begin{equation}\label{eq:modelvar}
      \|V^r_{\HH}(Y_k)\|_{2,x}
        \lesssim_r (1+\log(2+B_*))(1+l)\sigma^{1/2} J .
\end{equation}
For an outer multiplier supported away from zero,
\eqref{eq:ann} and \eqref{eq:error} give
\begin{equation}\label{eq:modelsq}
       \left(\sum_k\|Y_k\|_{2,x,y}^2\right)^{1/2}
              \lesssim (1+\log(2+B_*))(1+l)J .
\end{equation}

\subsection{Summing the differences}

For (i) and (ii), take $b_k=P(Nt)/M^D$ and $b'_k=Q(Nt)/M^d$ so that
$B_*\lesssim R^D$ on the support of $w$. Integrate \eqref{eq:modelvar}
against $|w|$ and apply \eqref{eq:diag}. The hypotheses on the spectra
follow from the outer cutoff and $\Pi_H$.
By \eqref{eq:liftbounds} the resulting bound is
$$
  \|V^4_j(Z_j(x,x))\|_{2,x}
       \lesssim_{r,\epsilon}(1+l)^2 R^{2-4/r-c/2+2\epsilon}
                      \|f\|_4\|g\|_4 .
$$
Choose $2<r<4$ so close to two that $2-4/r<c/8$ and choose
$0<\epsilon<c/16$. This is summable in $l$. The term $A_{j,0}$ has
$R=1$ and the same argument gives the required finite bound.

In (iv), $\phi$ vanishes near zero. Define the smooth annular multiplier
$\widetilde\phi(u)=\phi(u)/(2\pi i u)$. For $N$ sufficiently large,
$$
 \phi(M^D\xi)e(P(Nt)\xi)
    =\frac{M^D}{NP'(Nt)}\partial_t
                  \left(\widetilde\phi(M^D\xi)e(P(Nt)\xi)\right)
$$
on the support of $w$. This support is separated from zero.
The prefactor and its first derivative are $O(R^{-D})$ by the leading
term of $P$. Integrate by parts in \eqref{eq:model}.
When the derivative hits $w$ or the prefactor, apply \eqref{eq:modelsq}
with $\widetilde\phi$. When it hits $S_{j,t}$ the symbol $\psi(u)$
is replaced by $2\pi i u\psi(u)$, with coefficient
$NQ'(Nt)/M^d=O(R^d)$. Both cases therefore give
$$
 \left(\sum_j\|Z_j\|_{2,x,y}^2\right)^{1/2}
      \lesssim (1+l)^2 R^{d-D} J .
$$
All bounds are uniform in $t$ on the support, and the finitely many small
$N$ can be handled directly. At each $j$, different $y$ frequencies
in $Z_j$ give disjoint $x$ frequency bands after diagonal evaluation.
Consequently $\|Z_j(x,x)\|_{2,x}=\|Z_j\|_{2,x,y}$ by Plancherel.
The square sum bounds four-variation, and $D>d$ makes this contribution
summable by \eqref{eq:liftbounds}.

Finally $R^{6+D}N^{-1}$ is summable over $j\ge K(l+1)$ and $l\ge0$.
Thus Lemma~\ref{le:model} allows us to return to the original averages.
Together with (iii) and the discarded frequencies of
Section~\ref{sec:weyl} this proves Theorem~\ref{th:discrete}.

\section{Ergodic consequences}\label{sec:transfer}
\subsection{Bilinear convergence}

First take $P,Q$ with integer coefficients. Theorem~\ref{th:discrete}
transfers to the system by restricting the variation to a finite interval
of $j$. Apply \eqref{eq:target} to orbit values on an interval of length
$M$ enlarged at both ends by the largest displacement for these indices.
Square the inequality, integrate over $X$, divide by $M$ and let
$M\to\infty$. In the first product on the right bound the orbit supremum
by $\|f\|_\infty$ and use invariance for the square sum.
For the second use Cauchy--Schwarz in $X$ on the two squared fourth-power
norms. The enlargement is fixed while $M$ grows. Monotone convergence
in the range of indices gives the variation bound on the system.
Thus for bounded $f,g$ the averages with weight $w(n/2^j)/2^j$
converge almost everywhere, since finite variation excludes two different
subsequential limits.

Suppose $\E(g\mid\KK)=0$. We show that the smooth averages tend to zero
in $L^2$. Fix $l$ and replace $g$ by $\PP_{l,M^d}g$ with
$M=2^j/R$, interpreting convolution by means of the Koopman operator
$U_Tg=g\circ T$. More precisely, if $K_0$ is the convolution kernel,
use $\sum_m K_0(m)U_T^{-m}g$. For all sufficiently large $j$, the error
in $L^2$ is bounded by
$$
                     C_{w,P,Q}R^{-c}\|f\|_\infty\|g\|_2 .
$$
This is the one-variable replacement in \eqref{eq:adjoint} using
\eqref{eq:weyl} at $p=1$. To transfer it, truncate the absolutely summable
kernel at fixed $j,l$, allowing an error bounded by its $\ell^1$ tail
times a constant times $\|f\|_\infty\|g\|_2$ on both spaces.
Apply the finite orbit argument above and let the truncation tend to infinity.
The retained part has norm at most a constant times
$\|f\|_\infty\|\PP_{l,M^d}g\|_2$. The spectral measure of $g$ has no
atom at a rational frequency, since the corresponding eigenspaces are
fixed by powers of $U_T$. At fixed $l$ the multiplier tends to zero off
the finite set of centers, so the spectral theorem and dominated convergence
show that this last norm tends to zero. Now let $l\to\infty$.
The almost everywhere limit is therefore zero.

Take a countable family of smooth weights approximating $1_{[0,s]}$
in $L^1$ for each rational $s\in[1,2]$. On a common set of full measure,
the corresponding dyadic smooth averages all tend to zero.
For fixed approximants the error in the averages is bounded by
$\|f\|_\infty\|g\|_\infty$ times a Riemann sum for the absolute difference.
This gives the same conclusion with the sharp cutoff at $s2^j$.
A rational mesh of arbitrarily small size and the boundedness of the
summands now give the limit zero along all positive integer lengths.

When $g$ is invariant under $T^q$, split $n$ into residue classes modulo
$q$. The factor involving $g$ is constant along each class.
The remaining single polynomial averages converge almost everywhere
by \cite[Theorem~1]{Ba}. A bounded $\KK$-measurable $g$ can be approximated
in $L^2$ by its conditional expectations onto $\mathcal I(T^{s!})$.
For the difference use $\|f\|_\infty$ times Bourgain's positive maximal
operator along $P+Q$, bounded on $L^2$ by the same theorem.
Taking a subsequence with summable errors gives convergence for $g$.
This and the orthogonal case prove convergence in general.
Interchanging the two inputs replaces $(P,Q)$ by $(P+Q,-Q)$ and gives
the other cancellation assertion.

If $P,Q$ are integer-valued with rational coefficients, split $n$ modulo
a common multiple of the coefficient denominators.
On each residue class the new polynomials have integer coefficients
including their constant terms, and their degrees stay $D,d$. Indeed,
for a common denominator $b$ and $1\le a\le b$, every nonconstant
coefficient of $P(a+bn)$ or $Q(a+bn)$ contains a factor $b$ before
the division by the coefficient denominators, and the constant terms
$P(a),Q(a)$ are integers. The starting index $n=0$ can be shifted by one.
For a nonnegative input, each partial average is a convex combination
of the corresponding residue class averages. Hence the sum of their
maximal functions also gives the required single-polynomial maximal
bound for integer-valued times.
Recombining the finitely many averages proves Theorem~\ref{th:bilinear}.

\subsection{A common exceptional set}

Suppose first that $f$ is bounded and $\E(f\mid\KK)=0$.
For each integer $H\ge1$, the van der Corput inequality gives
$$
\begin{aligned}
 \limsup_N\sup_\theta |W_N^{P,\theta}f(x)|^2
 &\lesssim \frac{\|f\|_\infty^2}{H}\\
 &\quad+\frac1H\sum_{h=1}^H\limsup_N
   \abs{\frac1N\sum_{n=1}^N\overline{f(T^{P(n)}x)}f(T^{P(n+h)}x)}.
\end{aligned}
$$
To see the uniformity here, average the first $H$ shifts of the summand,
losing $O(H\|f\|_\infty/N)$ at the ends. Apply Cauchy--Schwarz to the
average in $n$ and expand the squared modulus of the shift average.
The diagonal contributes at most $\|f\|_\infty^2/H$, and for difference
$h$ the differenced exponential is the constant $e(h\theta)$.
For every $h\ge1$ the polynomial $P(n+h)-P(n)$ has degree $D-1\ge1$.
Theorem~\ref{th:bilinear} makes every term of the last sum zero on one
set of full measure, by countability. Letting $H\to\infty$ gives uniform
cancellation. For a periodic input $g$ with $g\circ T^q=g$, the sequence
$g(T^{P(n)}x)$ is periodic for almost every $x$. Indeed a period for
$P(n)$ modulo $q$ is $q$ times a common denominator of the coefficients.
Multiplying a periodic sequence by $e(n\theta)$ gives convergent averages
for all $\theta$, with limit zero for irrational $\theta$.

For $1<p<\infty$ approximate the rational part of $f$ by bounded periodic
functions and the remaining part by bounded functions of zero rational
conditional expectation, using truncation followed by subtraction of that
expectation. In either approximation take summable $L^p$ errors.
The supremum of the error over all $N$ and $\theta$ is bounded by the
positive polynomial maximal function of the absolute error, which has
summable $L^p$ norms by \cite[Theorem~1]{Ba}. This gives the common set
and all the stated limits in Theorem~\ref{th:ww}. The case $p=\infty$
follows by using $p=2$.

For completeness, if $T$ is noninvertible, encode the forward orbit
of the given inputs as a stationary process on one-sided sequences
and take its two-sided stationary extension. Conditional probabilities
over the one-sided projection exist on these standard Borel sequence spaces.
The full measure set obtained upstairs has conditional probability one
above almost every forward sequence. The convergence assertions for
nonnegative times depend only on the forward sequence, so they descend.
For the orthogonality condition, the averages of each input under every
power $T^{s!}$ converge in $L^p$ to its corresponding conditional expectation
for $1<p<\infty$. The forward averages have identical distributions on
both spaces, including the joint distributions with the forward coordinates.
For each $s$ the same sequence of forward-coordinate functions thus
converges in $L^p$ on the common one-sided law. Pulling its limit back
to either realization identifies the two conditional expectations.
Increasing $s$ and using martingale convergence gives the same identification
for the rational projections. For bounded inputs this reasoning uses $p=2$.

Finally let $T$ be totally ergodic and $\deg P\ge2$. For $f=1_A$ the
rational conditional expectation is the constant $\mu(A)$.
At $\theta=0$ Theorem~\ref{th:ww} gives the density $\mu(A)$ of the
return indices. For every noninteger $\theta$ it gives the limit zero
on the same set. Taking $N=n_J(x)$ and dividing by $J/N$ proves
\eqref{eq:return}. This conclusion concerns the indices $n_j(x)$.
The proof gives no simultaneous assertion for phases $e(P(n)\theta)$.

\medskip
\noindent\textbf{AI disclosure.} Codex assisted in developing, checking and writing
the arguments in this research draft. The author takes full responsibility for its contents.

\end{document}